\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{remark}{Remark}
\title{Coordinate-Marginal Independence in Orthogonal Latin-Square Encodings:\\
An Order-16 Cellular-Automaton Census}
\author{Poyi Liu\\\texttt{pybentz@duck.com}}
\date{\today}
\begin{document}
\maketitle

\begin{abstract}
An orthogonal pair of Latin squares gives a two-share encoding with uniform
marginal shares and deterministic reconstruction. Once symbols are labelled
by bits, the conditional distributions can be tested for independence from
the secret on every set of at most \(t\) share coordinates. We give an exact
character criterion for this property, identify it with the strength of the
binary orthogonal array obtained by fixing the secret, and show that for complete mappings of
\(\mathbb F_2^k\) it reduces to the graph-Walsh distance.
For order \(16\), we prove that every ceiling fibre that is a graph of a
bijection is a coordinate-permuted translate of the extended Hamming
\([8,4,4]\) code.

We apply the criterion to all diameter-five bipermutive cellular-automaton
orthogonal pairs of order \(16\). All \(852\) pairs have distance \(2\) under
the natural labels; exhaustive optimization over independent invertible
linear share labels gives distance \(4\) for \(604\) pairs and at least \(3\)
for all of them. The fibre theorem forces affine share-to-share maps for
every ceiling-attaining pair. The census finds that \(356\) pairs use one
linear part across secrets and \(248\) use exactly two. We also show that
all \(5{,}824\) linear complete mappings of \(\mathbb F_2^4\) reach the same
distance after an allowed linear share relabelling, so the census establishes
family-specific structure rather than an improvement over the linear group
baseline. A separately implemented Walsh--Hadamard audit reproduces the
census. These algebraic results do not establish implementation-level
side-channel security.
\end{abstract}



\section{Introduction}
Masking represents a sensitive value by several shares so that observations
of a limited number of share bits reveal little about the secret. A useful
first mathematical question is whether every marginal distribution on at
most \(t\) share coordinates is the same for every secret. This is a
distributional property: it is stronger and more precise than testing a
selected list of leakage functions, while remaining distinct from a
physical leakage or implementation-security claim. Fourier characters give
an exact finite test for this property.

Complete mappings of finite groups provide one structured source of
two-share constructions. They produce orthogonal Latin-square pairs, and
the associated character sums are graph-Walsh coefficients. Orthogonal
Latin squares provide a broader combinatorial description: they ensure
uniformity of each share and reconstruction from the pair, without
requiring the entries to arise from one group law. The goal here is to apply
the same exact finite test to a structured cellular-automaton family, record
the form of its ceiling-attaining fibres, and compare it with a group-based
baseline under the same linear share-label freedom.

The connection between Latin squares and cryptography is not new. Mariot
and Manzoni construct correlation-immune Boolean functions from orthogonal
arrays associated with mutually orthogonal cellular automata
\cite{MariotManzoni}. Their Boolean-function construction differs from
ours: we treat an orthogonal Latin-square pair itself as the two-share
encoder and study its secret-conditioned joint character spectrum.
Latin-square constructions have also been studied for threshold secret
sharing \cite{NuidaAdachi}. We make no claim that Latin squares are a new
cryptographic tool.

Graph-code dual distance and Walsh criteria already appear in
leakage-squeezing and complete-mapping masking work
\cite{Carlet2012,LiuCM}; our criterion is not a new general leakage metric.
The first-order one-mask problem was studied by Maghrebi et al.
\cite{MaghrebiEtAl}; Carlet et al. report the optimal four-bit construction
using the \([8,4,4]\) code and resistance order three \cite{Carlet2012}.
Their analysis concerns recoded shares under Hamming-weight and
Hamming-distance leakage models. Here we state an exact independence
property of coordinate marginals and make no device-model security claim.
We therefore present \(d=4\) as a finite combinatorial ceiling, not as a
new masking optimum. The narrower question is what fibre structures occur
in this CA family at that ceiling. Latin-square
constructions also appear in Latin-square-based substitution-permutation
encryption with Reed--Muller error correction \cite{AhmadHannusch}; that
work addresses a different goal.

Other adjacent cryptographic uses should be distinguished by their
security models. Orthogonal direct-sum masking derives implementation
protections from complementary subspaces and code structure
\cite{BringerEtAl}; Latin-square secret-sharing schemes study access to a
secret such as a square's autotopism \cite{StonesEtAl}. Neither asks for
the secret-conditioned coordinate marginals of the two shares considered
here.

Our main computation concerns all orthogonal pairs generated by
diameter-five bipermutive binary cellular automata at order \(16\).
Among \(852\) raw unordered pairs, \(604\) attain the order-\(16\) ceiling
\(d=4\) after independent invertible linear changes to the share bits.
This ceiling is also attained by every linear complete mapping of
\(\mathbb F_2^4\) after a suitable linear relabelling of one share. Within
the CA ceiling set, the fibre theorem forces fixed-secret share-to-share
maps to be affine in the natural labels; the census of distinct linear
parts is recorded below.
The computation is a family-specific structural census, not evidence of a
masking improvement.

\paragraph{Contributions and limits.}
We provide (i) an exact character formulation of secret-conditioned
coordinate-marginal independence and its orthogonal-array interpretation;
(ii) its reduction to the graph-Walsh criterion for complete mappings of
\(\mathbb F_2^k\); (iii) a structural classification of order-16 ceiling
fibres; and (iv) an exhaustive affine-label census for this CA family. The
general Fourier equivalence is elementary; the finite contribution is the
fibre theorem and the exact census with independently reproduced counts
within the stated family. We do not
enumerate all orthogonal
Latin-square pairs, all
complete mappings of groups of order \(16\), or arbitrary symbol
relabellings. We do not prove probing security, glitch resistance, or
measured leakage security.

\section{Encoding model and exact criterion}
Let \(X,R,A\) be finite sets of cardinality \(n=2^k\), and let
\(L_0,L_1:X\times R\to A\) be Latin squares whose superposition is
orthogonal. Fix a bit labelling \(\iota:A\to\mathbb F_2^k\), and choose
the mask \(R\) uniformly. For fixed secret \(x\), the shares are
\(S_0=L_0(x,R)\) and \(S_1=L_1(x,R)\).

\begin{theorem}[Correctness and uniformity]
Each share is uniform on \(A\) for every fixed secret, and the share pair
uniquely determines \((x,R)\).
\end{theorem}
\begin{proof}
Each row of a Latin square is a permutation, proving marginal uniformity.
Orthogonality makes \((x,r)\mapsto(L_0(x,r),L_1(x,r))\) bijective, which
gives deterministic reconstruction.
\end{proof}

For \(a,b\in\mathbb F_2^k\), put
\[
 \mu_{a,b}(x)=\frac1n\sum_{r\in R}
 (-1)^{\langle a,\iota(L_0(x,r))\rangle+
          \langle b,\iota(L_1(x,r))\rangle}.
\]
Define
\[
 d=\min\{\operatorname{wt}(a)+\operatorname{wt}(b):
 (a,b)\ne(0,0),\ \mu_{a,b}(x)\ne0\text{ for some }x\},
 \tag{1}
\]
with \(d=+\infty\) if the set is empty.

For \(n>1\), this minimum is finite: for any fixed secret the
share-pair distribution has support of size \(n\), strictly less than
\(n^2\), so it is not uniform on \(\mathbb F_2^{2k}\) and must have a
nonzero nontrivial Fourier coefficient.

\begin{theorem}[Character criterion and orthogonal arrays]
\label{thm:criterion}
For an orthogonal Latin-square pair and fixed labelling:
\begin{enumerate}
\item For nontrivial \((a,b)\), \(\mu_{a,b}(x)\) is constant in \(x\)
if and only if it vanishes for every \(x\).
\item The largest \(t\) for which every marginal distribution on every
set of at most \(t\) share-bit coordinates is independent of the secret
(equivalently, every Boolean observable of any such coordinate subset has
secret-independent expectation) is \(d-1\).
\item For fixed \(x\), the \(n\) labelled share pairs form a binary
orthogonal array \(OA(n,2k,2,t)\) exactly when all nontrivial
\(\mu_{a,b}(x)\) with total weight at most \(t\) vanish. Thus \(d\ge t+1\)
if and only if this array property holds for every secret.
\end{enumerate}
\end{theorem}
\begin{proof}
For \((a,b)\ne(0,0)\), orthogonality gives
\[
 \sum_x\mu_{a,b}(x)=\frac1n\sum_{u,v\in A}
 (-1)^{\langle a,\iota(u)\rangle+\langle b,\iota(v)\rangle}=0,
\]
since the sum factors into two character sums and at least one is
nontrivial. Thus a constant mean must be zero.

The characters
\(\chi_{a,b}(y_0,y_1)=(-1)^{\langle a,y_0\rangle+\langle b,y_1\rangle}\)
form a Fourier basis. A character is supported on exactly
\(\operatorname{wt}(a)+\operatorname{wt}(b)\) coordinate positions.
For any chosen set of coordinates, its characters form a basis for all
real-valued functions of those coordinates. Consequently, every marginal
on at most \(t\) coordinates is secret-independent exactly when all
nontrivial characters supported on at most \(t\) coordinates have
secret-independent means. Item 1 shows those means must be zero, so the
definition of \(d\) proves item 2. Finally, a distribution on
\(\mathbb F_2^{2k}\) is uniform on
every set of at most \(t\) coordinates exactly when its nontrivial
Fourier coefficients of weight at most \(t\) vanish. This is the
orthogonal-array condition.
\end{proof}

\begin{remark}
Latin rows already force all nontrivial characters involving just one
share to vanish. The resulting order \(d-1\) is a coordinate-marginal
independence order (equivalently, correlation immunity of the
secret-conditioned share-pair distribution). It is exact for this
distributional model, but it is not, by itself, a physical side-channel
security guarantee.
\end{remark}

\section{Complete-mapping specialization}
Let \(\theta:\mathbb F_2^k\to\mathbb F_2^k\) be a complete mapping, so
both \(\theta\) and \(r\mapsto r+\theta(r)\) are permutations. Use
\(L_0(x,r)=x+r\), \(L_1(x,r)=x+\theta(r)\), and let
\[
 W_\theta(a,b)=\sum_r
 (-1)^{\langle a,r\rangle+\langle b,\theta(r)\rangle}.
\]

\begin{theorem}
For this pair,
\[
 \mu_{a,b}(x)=(-1)^{\langle a+b,x\rangle}W_\theta(a,b)/2^k.
\]
For nontrivial \((a,b)\), a nonzero \(W_\theta(a,b)\) implies \(a\ne b\).
Hence \(d\) is the minimum weight of a nonzero graph-Walsh coefficient.
\end{theorem}
\begin{proof}
Substitution factors out the displayed secret-dependent sign. If exactly
one of \(a,b\) is zero, the Walsh sum vanishes because \(\theta\) and the
identity are permutations. If \(a=b\ne0\), it vanishes because
\(r+\theta(r)\) is a permutation. Therefore any nonzero coefficient has
\(a+b\ne0\), and its sign varies with \(x\). This proves the claimed
equality with the graph-Walsh minimum weight.
\end{proof}

\section{Order-16 cellular-automaton census}
\subsection{Family and classification}
Write \(x=(x_0,\ldots,x_3)\), \(r=(r_0,\ldots,r_3)\), and let
\(z=(x_0,\ldots,x_3,r_0,\ldots,r_3)\). For each Boolean function
\(\phi:\mathbb F_2^3\to\mathbb F_2\), define a square \(L_\phi\) by
\[
 (L_\phi(x,r))_j
 =z_j\oplus\phi(z_{j+1}+2z_{j+2}+4z_{j+3})\oplus z_{j+4},
 \qquad 0\le j<4,
\]
where the truth-table index is the ordinary integer encoding of the three
displayed bits and all output operations are in \(\mathbb F_2\). This is
the diameter-five bipermutive rule: its leftmost and rightmost inputs each
enter additively, while the middle three-input truth table is arbitrary.
We encode a truth table by the integer
\(\phi=\sum_{q=0}^{7}2^q\phi(q)\), so bit \(q\) of this integer is the
truth-table value at input \(q\). There are \(2^8=256\) such truth tables.

For fixed \(x\), the equations for output bits \(0,1,2,3\) determine
\(r_0,r_1,r_2,r_3\) in that order, since the coefficient of the new
right endpoint \(r_j\) is one. For fixed \(r\), they determine
\(x_3,x_2,x_1,x_0\) in reverse order, since the coefficient of the new
left endpoint \(x_j\) is one. Thus every \(L_\phi\) is Latin. Testing
each unordered pair of distinct rules, all \(\binom{256}{2}=32{,}640\)
rule pairs are tested for orthogonality; \(852\) pass. Orthogonal pairs
from bipermutive cellular automata have prior
treatments \cite{MariotFormentiLeporati}; we reconstruct the full labeled
order-16 family to compute secret-conditioned spectra and
label-optimized distances.

We classify a square as group-isotopic by forming its principal loop
(normalize the first row and column) and testing associativity. The
pair family has \(260\) pairs with both components group-isotopic and
\(592\) with both components non-group-isotopic; there are no pairs
with exactly one such component. Componentwise isotopy does not itself
classify the pair as a complete-mapping construction.

\subsection{Exact affine-basis optimization}
For each pair, exact integer sums
\[
 H_{a,b}(x)=\sum_{r=0}^{15}
 (-1)^{\langle a,L_0(x,r)\rangle+\langle b,L_1(x,r)\rangle}
\]
determine its character-support matrix, defined by
\(S[a,b]=1\) if \(H_{a,b}(x)\ne0\) for at least one secret \(x\), and
\(S[a,b]=0\) otherwise. A fixed-label distance is the least total
character weight among entries marked \(1\). For an ordered
character basis \(A=(a_1,\ldots,a_4)\), relabelled-coordinate
characters of weight one and two correspond to \(a_i\) and
\(a_i+a_j\). Therefore bases \(A,B\) attain \(d\ge4\) exactly when
\(S[a,b]=0\) for
\[
 a\in A\cup\{a_i+a_j:i<j\},\ b\in B,
\qquad\text{and}\qquad
 a\in A,\ b\in\{b_i+b_j:i<j\}.
\]
These are precisely the cross-share characters of total weight two or
three; same-share characters of positive weight vanish by the Latin
property. The number of ordered bases of \(\mathbb F_2^4\) is
\((16-1)(16-2)(16-4)(16-8)=20{,}160\). We enumerate all first-share
bases, prune compatible second-share vectors using the exact support
matrix, check independent four-subsets, and include all coordinate
orders. This counts all \(20{,}160^2\) independent linear basis pairs.
Affine translations are omitted because they only multiply character
means by signs and therefore do not change their zero/nonzero support.
The \(d\ge3\) and \(d\ge4\) tests inspect every relevant character exactly;
all sums are integers, so support decisions use no floating-point
tolerance.

The computation therefore has a finite, auditable pipeline: construct the
256 tables from their truth tables; retain every orthogonal unordered pair;
compute \(S\) by exact integer sums; enumerate all ordered bases for each
share; and score each basis pair by the minimum weight of its supported
characters. Since the natural-label distance is always two, the
optimization need only decide whether each pair reaches three or four.
Rao's bound supplies the upper limit four, while the tests above
characterize attainment of that limit exactly.

\subsection{Results}
Rao's bound gives \(d\le4\): strength \(4\) would require an
\(OA(16,8,2,4)\), while Rao's lower bound \cite{HedayatSloaneStufken} is
\(1+8+\binom{8}{2}=37\) runs.

The order-16 ceiling has a precise fibre description.
\begin{theorem}[Structure of a ceiling fibre]
Let \(f:\mathbb F_2^4\to\mathbb F_2^4\) be a bijection. Its graph
\(C_f=\{(u,f(u)):u\in\mathbb F_2^4\}\) is an
\(OA(16,8,2,3)\) if and only if
\[
 f(u)=P(I+J)u+c,
\]
where \(P\) is a permutation matrix, \(J\) is the \(4\times4\)
all-ones matrix over \(\mathbb F_2\), and \(c\in\mathbb F_2^4\).
Consequently, an order-16 orthogonal Latin-square encoder has \(d=4\)
under fixed bijective bit labels if and only if every fixed-secret fibre
permutation has this form.
\end{theorem}
\begin{proof}
For \(w\in\mathbb F_2^8\), put
\(S(w)=8-2\operatorname{wt}(w)=\sum_{j=1}^8(-1)^{w_j}\).
Strength three gives
\[
 \sum_{w\in C_f}S(w)=0,\qquad
 \sum_{w\in C_f}S(w)^2=128,\qquad
 \sum_{w\in C_f}S(w)^3=0,
\]
by expanding the powers and using balance on at most three coordinates.
Translate any point of \(C_f\) to zero; bit translations preserve the
orthogonal-array property. Removing the zero point from these three sums
gives \(-8,64,-512\), respectively. Hence
\[
 \sum_{w\in C_f\setminus\{0\}} S(w)^2(S(w)+8)=0.
\]
Each term is nonnegative, so each nonzero translated point has weight
four or eight. The first-moment sum also shows that there are fourteen
points at weight four and one at weight eight from each chosen origin.
Since the origin can be any point of the array, every two distinct points
of \(C_f\) differ in four or eight coordinates.

Translate the output so that \(f(0)=0\). Every graph point then has even
weight, so \(f(u)\) and \(u\) have the same parity. If two inputs differ
in one coordinate, their graph points are at distance four or eight; the
output blocks have length four, so their outputs differ in exactly three
coordinates. It follows that
\(f(e_i)=\mathbf{1}+e_{\pi(i)}\) for a permutation \(\pi\) of the four
coordinates. For distinct \(i,j\), the graph point at input
\(e_i+e_j\) has output weight two and lies at output distance three from
both \(f(e_i)\) and \(f(e_j)\); therefore
\(f(e_i+e_j)=e_{\pi(i)}+e_{\pi(j)}\). For an input of weight three,
the output has weight one and adjacency to these weight-two inputs forces
it to be the unit vector indexed by the missing coordinate under \(\pi\).
Finally, the input \(\mathbf{1}\) maps to \(\mathbf{1}\), since its output weight is
zero or four and bijectivity excludes zero. These values give
\(f(u)=P(I+J)u\) when \(f(0)=0\). Undoing the output translation adds
\(c\).

Conversely, the graph of \(I+J\) is the self-dual extended Hamming
\([8,4,4]\) code. Output coordinate permutations and translations
preserve its strength-three array property. For an encoder, the character
criterion identifies \(d\ge4\) with strength three in every fixed-secret
fibre, and the Rao bound above rules out \(d>4\).
\end{proof}

Under natural output labels, every pair has \(d=2\). The weight-one
characters vanish because each share is uniform, while each pair has at
least one nonzero cross-share character of weight two. Independent linear
changes of bit coordinates improve the minimum distance to at least three
for every pair; \(604\) reach the Rao ceiling \(d=4\), and the remaining
\(248\) reach \(d=3\). These counts summarize an exact search over all
ordered basis pairs, not a random sample of labels.

\begin{center}
\begin{tabular}{@{}lrrl@{}}
\toprule
Quantity & Count & Natural labels & Best over linear bit bases\\
\midrule
Diameter-five CA rules & 256 & Latin squares & ---\\
Orthogonal CA pairs & 852 & \(d=2\) for all & \(d\ge3\) for all\\
Ceiling-attaining pairs & 604 & included above & \(d=4\)\\
Both components group-isotopic & 260 & \(d=2\) for all & 212 attain \(d=4\)\\
Both components non-group-isotopic & 592 & \(d=2\) for all & 392 attain \(d=4\)\\
\bottomrule
\end{tabular}
\end{center}

At their recorded witness bases, \(356\) ceiling-attaining pairs have
\(14\) nonzero weight-four character pairs, and \(248\) have \(22\).
For all \(604\), exhaustive counting shows every ceiling-attaining basis
retains its pair's recorded weight-four support count:
\[
\begin{array}{c|r|r|r}
\text{weight-four profile}&\text{pairs}&\text{attaining basis pairs per pair}
&\text{first-share bases with a partner}\\ \hline
14&356&483{,}840&20{,}160\\
22&248&27{,}648&1{,}152
\end{array}
\]
Both profile types occur in both component classes. For profile \(14\),
there are \(164\) both-group-isotopic pairs and \(192\)
both-non-group-component pairs; for profile \(22\), the counts are
\(48\) and \(200\), respectively. The per-pair numbers of attaining
basis pairs and first-share bases agree within each profile type across
these classes. The pair
\((\phi_1,\phi_2)=(1,84)\) is a non-group-isotopic \(d=4\) witness;
\((0,15)\) is a group-isotopic control with the same \(14\)-character
profile. These component-isotopy counts describe the enumerated CA family;
they do not separate the corresponding share distributions or establish a
masking advantage.

The integer labels above encode the truth-table supports
\(\{q:\phi(q)=1\}\): the non-group-isotopic witness \((1,84)\) has
supports \(\{0\}\) and \(\{2,4,6\}\), respectively, while the
group-isotopic control \((0,15)\) has supports \(\varnothing\) and
\(\{0,1,2,3\}\). One attaining ordered pair of character bases for the
witness is \(A=(1,2,4,8)\), \(B=(7,10,12,15)\); for the control it is
\(A=(1,2,4,8)\), \(B=(5,9,11,13)\). Here each entry is a four-bit
character mask, as in the basis convention above. Both examples have
distance four and the same fourteen-character weight-four profile.

For each fixed secret \(x\), define the fibre permutation \(p_x\) by
\(p_x(u)=L_1(x,r)\) where \(u=L_0(x,r)\). The theorem shows that every
one of the \(604\) ceiling-attaining pairs has affine fibre permutations
\(p_x(u)=M_xu+c_x\), with invertible \(M_x\), in the natural symbol
labels. The census finds that for \(356\) pairs the same matrix \(M_x=M\)
works for every secret, and \(x\mapsto c_x\) is a bijection. Reindexing the uniform mask by
\(u=L_0(x,r)\) and recoding the secret by \(c_x\) makes these share
distributions exactly those of ordinary linear two-share masking with
coupling matrix \(M\). The other \(248\) pairs have exactly two distinct
matrices \(M_x\) as the secret varies. This is a finite census of the
current CA family and the natural symbol labels; it is not a classification
of all order-16 orthogonal Latin-square encoders.

The profile count is the number of nonzero cross-share characters in the
first possible layer, of total weight four, after a basis pair attains
\(d=4\). It records more than the minimum distance, but it remains a
finite algebraic descriptor rather than a leakage magnitude under a
physical device model. The class split and equality of basis counts are
given above. For the recorded attaining labels, every nonzero conditional
character mean has absolute value one: a supported parity is fully
determined once the secret is fixed. Each fixed-secret fibre has fourteen
supported characters of weight four and one of weight eight; the pair-level
counts \(14\) and \(22\) count the union of weight-four supports over all
secrets. These counts describe which parities are determined, not small
leakage magnitudes.

\paragraph{Matched linear complete-mapping baseline.}
The natural-label census of the \(5{,}824\) linear complete mappings of
\(\mathbb F_2^4\) has graph-Walsh distance \(2\) for \(3{,}888\) maps and
\(3\) for \(1{,}936\). Under the same independent-linear-label allowance
used for the CA pairs, every one reaches \(d=4\). To see this, write a
linear complete mapping as \(\theta\), and let \(J\) be the \(4\times4\)
all-ones matrix over \(\mathbb F_2\). The standard shares have the form
\((u,\theta u+(\theta+I)x)\). Relabel the second share by
\(Q=(I+J)\theta^{-1}\), which is invertible. The resulting fixed-secret
fibre is \((u,(I+J)u+Q(\theta+I)x)\). The graph of \(I+J\) is the
self-dual extended Hamming \([8,4,4]\) code, so its character distance is
\(4\), with fourteen nonzero characters at weight four and one at weight
eight. Thus the optimized CA ceiling matches a linear group construction
for every linear complete mapping in this census. This comparison concerns
the stated linear family and label class; it is not a census of nonlinear
complete mappings or of every group of order \(16\).

\paragraph{Smaller orders.}
At order \(4\), the four CA pairs have \(d=2\) under every independent
invertible linear bit basis. At order \(8\), all \(36\) CA pairs have
natural-label distance \(2\), but each can reach \(3\) under some
affine bit basis. The \(384\) complete mappings of \(\mathbb F_2^3\)
also attain \(3\) under some affine labels. Thus the order-\(8\) CA
family reaches, but does not exceed, the group-based benchmark studied
here. These are finite-family comparisons, not enumerations of all
Latin-square pairs.

\section{Interpretation and limitations}
For this diameter-five CA family, linear output-bit basis optimization
raises every natural-label distance from \(2\) to at least \(3\), and
\(604\) pairs reach the order-\(16\) ceiling \(4\). The direct fibre check
shows that these ceiling cases have affine share-to-share relations in the
natural labels, with one or two linear parts as described above. The
matched linear complete-mapping comparison reaches the same ceiling for all
\(5{,}824\) maps after independent linear relabelling. The current results
therefore establish a reproducible structural census for this CA family;
they do not show a masking improvement over the linear complete-mapping
baseline or over prior leakage-squeezing constructions.

The search covers affine bit labels, not arbitrary permutations of the
\(16\) symbols, all order-\(16\) orthogonal Latin squares, nonlinear
complete mappings, or larger orders. Coordinate-marginal independence
alone does not prove probing security or account for glitches, transitions,
physical leakage, or implementation costs.

\section{Conclusion and open directions}
The exact character criterion connects secret-conditioned coordinate
marginals with orthogonal-array strength, and the order-16 fibre theorem
identifies the structure forced at the ceiling. The exhaustive census shows
how often that structure occurs in the specified bipermutive cellular-
automaton family and how it compares with the linear complete-mapping
baseline. The results are structural and finite; they do not establish a
masking advantage or implementation-level security improvement. Natural
extensions include testing unrestricted symbol relabellings, other
order-16 orthogonal Latin-square pairs, and analogous families at larger
orders.

\section{Reproducibility}
The source bundle contains the enumeration scripts, stored result files,
and the Python audit and structure-check scripts. The Hexagon-compatible
archive stores ancillary files under \texttt{anc/}; JavaScript source files
use the suffix \texttt{.js.txt} to meet the archive's file-type restrictions.
After downloading, copy the contents of \texttt{anc/} to the project
directory and rename each \texttt{.js.txt} file to \texttt{.js}. With
Node.js v22.23.5 and Python 3, run the following commands from the project
directory to regenerate the primary order-16 census and its checks:
\begin{verbatim}
node order16_ca_vs_linear_group.js
node order16_affine_basis_pilot.js
node order16_d4_profile_census.js
node order16_d4_all_bases_census.js
node order16_d4_census_summarize.js
node order16_d4_witness_verify.js
node audit_order16_affine_census_independent.js
python verify_independent.py
python verify_structure.py
python check_b4.py
python check_mag.py
node small_order_ols_compare.js
node affine_label_sensitivity.js
node order8_catalog_screen.js
node order8_label_opt_search.js
\end{verbatim}
The affine-basis script now runs the full 852-pair sweep by default. A
deliberately limited pilot must be requested with \texttt{--pilot}; it writes
to a separate output file and cannot replace the full result file. In
Claude's reported runs, the all-bases census took about 257 seconds and the
independent JavaScript audit about 219 seconds; runtimes vary by machine.
The Python checks took 9 seconds for \texttt{verify\_independent.py},
19 seconds for \texttt{verify\_structure.py}, and about 30 seconds for
\texttt{check\_mag.py}; \texttt{check\_b4.py} completed successfully.

The independent JavaScript audit computes conditional character sums by
per-secret Walsh--Hadamard transforms and reproduces the \(852\) pairs,
isotopy counts, \(604\) ceiling pairs, and per-pair all-basis counts. Each
secret determines a histogram on the \(16^2\) possible share-pair space; an
eight-coordinate transform yields all integer character sums for that row.
The Python checks verify the orthogonal-pair census, affine fibre profiles,
the order-16 fibre classification, and character magnitudes. These are
computational cross-checks, not formal proofs of the programs. The source
bundle accompanying this preprint contains the scripts and result files
needed to reproduce the reported searches.

\section*{Research provenance and AI assistance}
Poyi Liu defined and directed this research project and is responsible for
the mathematical claims and the final manuscript. OpenAI ChatGPT assisted
with research scoping, mathematical exposition, code development, a
separately written computational audit, and manuscript revision. Claude
(Anthropic) wrote the Python verification scripts and provided
referee-style reviews of the claims and reproducibility. These AI systems
provided research and writing assistance; they are not authors. The author
reviewed the proofs, code, data, and citations and takes responsibility for
the final version.


\begin{thebibliography}{10}
\bibitem{MariotManzoni}
L. Mariot and L. Manzoni, Building correlation immune functions from
sets of mutually orthogonal cellular automata, in \emph{AUTOMATA 2023},
Lecture Notes in Computer Science, vol. 14152, Springer, 2023.
\url{https://doi.org/10.1007/978-3-031-42250-8_11}.
\bibitem{MariotFormentiLeporati}
L. Mariot, E. Formenti, and A. Leporati, Enumerating orthogonal Latin
squares generated by bipermutive cellular automata, in \emph{AUTOMATA},
2017. \url{https://doi.org/10.1007/978-3-319-58631-1_12}.
\bibitem{NuidaAdachi}
K. Nuida and T. Adachi, On weighted-sum orthogonal Latin squares and
secret sharing, \emph{IEICE Transactions on Fundamentals}, E107-A(9),
1492--1495, 2024. \url{https://doi.org/10.1587/transfun.2023DML0002}.
\bibitem{Carlet2012}
C. Carlet, J.-L. Danger, S. Guilley, and H. Maghrebi, Leakage squeezing of
order two, in \emph{INDOCRYPT 2012}, Lecture Notes in Computer Science,
vol. 7668, 120--139, 2012. IACR ePrint 2012/567.
\url{https://eprint.iacr.org/2012/567}.
\bibitem{MaghrebiEtAl}
H. Maghrebi, C. Carlet, S. Guilley, and J.-L. Danger, Optimal first-order
masking with linear and non-linear bijections, in \emph{Progress in
Cryptology--AFRICACRYPT 2012}, Lecture Notes in Computer Science, vol. 7374,
360--377, Springer, 2012.
\url{https://doi.org/10.1007/978-3-642-31410-0_22}.
\bibitem{AhmadHannusch}
H. Ahmad and C. Hannusch, A scalable symmetric cryptographic scheme based
on Latin square, permutations, and Reed--Muller codes for resilient
encryption, \emph{Cryptography}, 9(4), 70, 2025.
\url{https://doi.org/10.3390/cryptography9040070}.
\bibitem{HedayatSloaneStufken}
A. S. Hedayat, N. J. A. Sloane, and J. Stufken,
\emph{Orthogonal Arrays: Theory and Applications}, Springer, 1999.
\bibitem{BringerEtAl}
J. Bringer, C. Carlet, H. Chabanne, S. Guilley, and H. Maghrebi,
Orthogonal direct sum masking: a smartcard friendly computation paradigm
in a code, with builtin protection against side-channel and fault attacks,
IACR Cryptology ePrint Archive, Report 2014/665, 2014.
\url{https://eprint.iacr.org/2014/665}.
\bibitem{StonesEtAl}
R. J. Stones, M. Su, X. Liu, G. Wang, and S. Lin,
A Latin square autotopism secret sharing scheme,
\emph{Designs, Codes and Cryptography}, 80(3), 635--650, 2016.
\url{https://doi.org/10.1007/s10623-015-0123-1}.
\bibitem{LiuCM}
P. Liu, Complete-Mapping Masking: Characterization, Equivalence with
Inner-Product Masking and Leakage Squeezing, and Finite-Geometry Limits
on Linear Couplings, preprint, 2026.
\url{https://hexagonmath.org/2612.02326v1}.
\end{thebibliography}
\end{document}